\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,
  urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{introtheorem}{Theorem}

\newtheorem{introcorollary}[introtheorem]{Corollary}
\newtheorem{lemma}{Lemma}[section]

\numberwithin{equation}{section}
\newcommand{\Fp}{\mathbb F_p}
\newcommand{\Zp}{\mathbb Z_p}

\allowdisplaybreaks[1]
\newcommand{\leg}[2]{\left(\frac{#1}{#2}\right)}

\newcommand{\cc}{\mathcal C}
\newcommand{\dd}{\mathcal D}
\newcommand{\prf}[1]{See \hyperref[#1]{Section~\ref*{#1}} for the proof.}
\tikzset{basic/.style={rounded corners,draw,text width=37mm,align=center,inner sep=4pt,font=\small},
result/.style={basic,thick,fill=gray!10},ext/.style={basic,dashed,draw=citeblue},assume/.style={basic,densely dotted,very thick},arr/.style={-{Stealth[length=2.2mm]},semithick}}

\title[Cartier coefficients and a quartic period]{Cartier coefficients of a genus-six curve and truncated periods at discriminant \texorpdfstring{$-24$}{-24}}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Independent researcher, Medell\'in, Colombia}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\address{Independent researcher}
\makeatletter
\let\setresearchauthors\@setauthors
\renewcommand{\@setauthors}{\setresearchauthors
  \par\nobreak\vskip-2pt\centerline{\normalfont\small\itshape Research Manuscript}\nobreak\vskip1pt}
\makeatother
\date{December 26, 2026}
\hypersetup{pdftitle={Cartier coefficients of a genus-six curve and truncated periods at discriminant -24},pdfauthor={Santiago Pineda Montoya and Vedran Men{\dj}u\v{s}i\'c}}
\begin{document}
\begin{abstract}
We compute the second Euler derivative of a cubic truncated period at inert primes modulo $p$ by tracing differentials through an explicit elliptic quotient. This determines the binomial factor in two unweighted supercongruences modulo $p^3$. At a Fricke fixed point we compare the second derivatives of the cubic and quartic periods modulo $p^2$. We deduce moment and reciprocal-weight formulas, using the derivative of a Hecke root for the split third digits.
\end{abstract}
\maketitle\enlargethispage{3pt}
\tableofcontents
\section{Introduction}
At a double zero the first two coefficients of a truncated period can both vanish modulo $p$ while the second derivative still carries arithmetic information. This phenomenon connects two sets of problems of Z.-H.~Sun, the reciprocal sums in \cite[Conjectures 2.28--2.30]{SC} and their later versions in \cite[Conjectures 5.28--5.30]{SA}, and the polynomial moments in \cite[Conjectures 2.30--2.31]{SP}. We evaluate the same two second moments for all these questions.

Guo and Zudilin \cite{GZ} proved $8K_4+S_4\equiv ep\bmod p^3$ for all $p>3$. The split quartic value was obtained by Sun and Ye \cite[Theorem 1.12]{SY}. Sun \cite[Theorem 4.2 and (4.4)]{S26} gives the split quartic sum with denominator $k+1$ through $p-2$ and its first moment without this denominator through $p-1$. His reductions \cite[Theorem 2.2]{S26} also yield the split higher polynomial moments. We retain these entries to compare both periods in one normalization. Pineda Montoya and Men\dj u\v{s}i\'c \cite[Theorem 14.6]{MS} give the two unweighted sums in terms of a common moment. Our first task is to remove precisely that moment from their inert formula. Our second task is to retain one more digit in the comparison of second derivatives in \cite[(14.4)]{MS}. For the first moments we use the modular method of Beukers \cite{Be}. Our local calculation specializes the method of \cite[proof of Theorem 14.7]{MS} to the two source periods, whose moments are outside its Domb and Almkvist--Zudilin table. We use the genus-three quotient studied by Kodama, Top and Washio \cite[pp.~400--403]{KTW} and specify the map and the two trace factors needed here.

\subsection{Notation}
Let $p>3$ be prime. Put $e=(p/3)$, $r=(2/p)$ in Legendre notation, $h=(p-1)/2$, and
\[
 R=\binom{h}{\lfloor p/24\rfloor}\binom{h}{\lfloor5p/24\rfloor},
 \qquad s_{3,k}=\frac{\binom{2k}k^2\binom{3k}k}{216^k},
 \quad s_{4,k}=\frac{\binom{2k}k^2\binom{4k}{2k}}{2304^k}.
\]
Define the seven sums for each $d=3,4$ by
\[
 (S_d,K_d,T_d,U_d,C_d,D_d,V_d)
 =\sum_{k=0}^{p-1}s_{d,k}
 \left(1,k,k^2,k^3,\frac1{k+1},\frac1{(k+1)^2},\frac1{2k-1}\right).
\]
Rational summands are cancelled before reduction. The factors $p$ at $k=p-1$ and $k=(p+1)/2$ in the denominators are absorbed by the numerator, by the factorial valuation formula. The split condition $er=1$ means $p\equiv1,5,7,11\bmod24$. Otherwise $er=-1$ and we call $p$ inert. These are the two signs of $(-6/p)$.

\subsection{Main results}
\begin{introtheorem}[Cartier evaluation]\label{A}
For each prime $p>3$ use the notation above. At split primes
$S_3\equiv(3/p)R\bmod p$. At inert primes the following residues hold in $\Fp$.
\[
\begin{array}{c|rrrr}
p\bmod24&13&17&19&23\\\hline
72T_3/R&5&-5&-77&77\\
RS_3/p^2&-7/5&7/5&1/11&-1/11\\
RS_4/p^2&1/5&1/5&-1/77&-1/77
\end{array}
\]
\end{introtheorem}
\prf{cartier} The independent derivation of the last two lines from a boundary identity is in \S\ref{inert}.
\begin{introtheorem}[Inert moments]\label{B}
If $p>3$ is prime and $er=-1$, put $C=C_3$. Then modulo $p^2$,
\begin{align*}
 128T_4&\equiv36rT_3-(2r+1)ep,\\
 (T_3,U_3)&\equiv(-C/9+ep/12,-C/6+53ep/216),\\
 (D_3,V_3)&\equiv(13C/2-(1+3e/2)p,2C/9-ep/6),\\
 128eT_4&\equiv4C-(1+e)p,\quad 1024eU_4\equiv6C+(19-3e)p/2,\\
 3eC_4&\equiv-8C+(2e+4)p,\quad 9eD_4\equiv-176C+(35e-8)p,\\
 36eV_4&\equiv-4C+(e-6)p .
\end{align*}
\end{introtheorem}
\prf{inert} The calculation uses the canonical quotient congruences of \cite[\S\S4.3 and 14.3]{MS}.
\begin{introtheorem}[Split moments]\label{C}
Suppose $p>3$ is prime and $er=1$. Write $p=ax^2+(6/a)y^2$ with $a=1$ or $2$, and $L=4ax^2$. The following formulas hold modulo $p^3$, except for $D_3,D_4$ which are read modulo $p^2$.
\begin{align*}
 T_3&\equiv L/24-p/12+ep/18-5p^2/(36L),\\
 U_3&\equiv23L/432-23p/216+11ep/54-43p^2/(216L),\\
 C_3&\equiv7L/8+(e-7)p/4-p^2,\qquad D_3\equiv43L/16+(e-51)p/8,\\
 V_3&\equiv-23L/36+(23-2e)p/18+5p^2/(6L),\\
 256eT_4&\equiv3L-8p-4p^2/L,\quad4096eU_4\equiv13L+12p-16p^2/L,\\
 3eC_4&\equiv L+2p-3ep^2,\quad9eD_4\equiv70L-(148+9e)p,\\
 72eV_4&\equiv-55L+98p+56p^2/L .
\end{align*}
\end{introtheorem}
\prf{split} The two positive reduced primitive forms of discriminant $-24$ are $(1,0,6)$ and $(2,0,3)$, giving the alternatives by the representation theorem for binary quadratic forms \cite[Ch.~1]{Cox}. Reduction modulo 3 gives $e=1,-1$, respectively.
\begin{introcorollary}[Reciprocal residues]\label{D}
For every prime $p>3$ the following table holds modulo $p$.
\[
\begin{array}{c|rrrrrrrr}
 p\bmod24&1&5&7&11&13&17&19&23\\\hline
 8C_3/R&7&-7&-7&7&-5&5&77&-77\\
 3C_4/R&1&1&-1&-1&5&5&-77&-77
\end{array}
\]
\end{introcorollary}
\prf{split} We derive the split residues separately at first precision.
\section{Proof strategy and dependencies}
Two projections of the Cartier matrix detect the square of a scalar. At a supersingular prime we first remove the polar parts of a differential of the second kind. The two additional digits needed for the other sums come from different sources. An odd local coordinate determines the inert comparison, while the split calculation uses modular differentiation.
\begin{center}
\begin{tikzpicture}
\node[ext] (a) at (0,0) {Curve in \cite{KTW}\\Duality \cite{St}};
\node[basic] (b) at (0,-1.55) {Cover and trace\\\S\ref{cover}};
\node[basic] (c) at (0,-3.1) {Cartier and poles\\\S\ref{cartier}};
\node[ext] (d) at (4.7,0) {Periods and\\local formulas \cite{MS}};
\node[ext] (e) at (9.4,0) {Hecke polynomial\\\cite{Be}};
\node[basic] (f) at (4.7,-1.55) {Odd coordinate\\\S\ref{inert}};
\node[basic] (g) at (9.4,-1.55) {Unit root\\\S\ref{split}};
\node[basic] (h) at (7.05,-3.1) {Recurrences\\\S\ref{rec}};
\node[result] (i) at (0,-4.65) {Theorem~\ref{A}};
\node[result] (j) at (4.7,-4.65) {Theorem~\ref{B}};
\node[result] (k) at (9.4,-4.65) {Theorem~\ref{C}};
\node[result] (l) at (2.35,-6.15) {Corollary~\ref{D}};
\draw[arr](a)--(b);\draw[arr](b)--(c);\draw[arr](c)--(i);
\draw[arr](d.west)--++(-.25,0)|-(c.east);
\draw[arr](d)--(f);\draw[arr](d.south east)--(g.north west);\draw[arr](e)--(g);
\draw[arr](f)--(j);\draw[arr](g)--(k);
\draw[arr](h)--(j);\draw[arr](h)--(k);
\draw[arr](i)--(l);\draw[arr](j)--(l);
\end{tikzpicture}
\end{center}
Thin boxes denote internal calculations, gray boxes the main results and dashed boxes external results. The unweighted residues in Theorem~\ref{A} use the input from \cite{MS} or, equivalently, the boundary calculation in \S\ref{inert}. The split part of Corollary~\ref{D} uses the first-digit argument in \S\ref{split}.

\section{An elliptic quotient and two traces}\label{cover}
We work in an algebraic closure of $\Fp$. Write $\rho^2=2$, $\sigma_0^2=3$, $a=\rho(1+\sigma_0)/2$, $b=\rho(\sigma_0-1)/2$, $t=(2-\rho)/4$. Consider the smooth projective models
\[
 \dd:\ y^2=x^{13}+x,\qquad
 \cc:\ Y^2=F(z)=(z+2)(z^6-6z^4+9z^2-2).
\]
The first map is the quotient by $(x,y)\mapsto(1/x,y/x^7)$, given by
$z=x+1/x$, $Y=y(x+1)/x^4$. These coordinates are invariant, satisfy the displayed equation and generate a subfield of index two since $x^2-zx+1=0$. Set
\begin{align*}
 U&=(z+2)(z+a),\quad B=(z^2-b^2)(z-\rho),\quad w=U/B,\quad c=w(-\rho),\quad d=w(a),\\
 \delta&=(-3\rho-2+\rho\sigma_0+2\sigma_0)/12,\quad
 \kappa^2=18\rho(1+\sigma_0),\\
 u&=\rho(\sigma_0-3)/2,\qquad L(z)=z^2+z-1+u,\\
 P&=t/54-1/48,\qquad Q=t^2/2916-t/648+1/864.
\end{align*}
Here $U,B,L$ are local polynomial names in this section. Define $E$ by $v^2=\xi^3+P\xi+Q$ and $\eta=d\xi/v$.
\begin{lemma}\label{map}
There is a separable map of degree three from $\cc$ to $E$ given by
\[
 \xi=\delta(w-(c+d)/3),\qquad v=\delta w'Y/(\kappa L).
\]
\end{lemma}
\begin{proof}
With $a^2=2+\sigma_0$, $b^2=2-\sigma_0$, $ab=1$, one has
$F=(z+2)(z^2-a^2)(z^2-b^2)(z^2-2)$.
For an explicit check of the map, expansion of the coefficient of $w$ and the constant coefficient gives
\[
 P=-\delta^2(c^2-cd+d^2)/3,\qquad
 Q=\delta^3(c+d)(-2c+d)(c-2d)/27.
\]
Thus $\xi^3+P\xi+Q=\delta^3w(w-c)(w-d)$. On multiplying out and reducing squares of the radicals one obtains
\[
 F(U'B-UB')^2=\delta\kappa^2 L^2 B U(U-cB)(U-dB).
\]
Dividing by $\kappa^2L^2B^4/\delta^2$ verifies the second coordinate.
The norms of $\delta,c,d,c-d$ in $\mathbb Q(\rho,\sigma_0)$ are $1/1296,1/144,1/9,1/144$, so the displayed cubic has three distinct roots after reduction. The seven finite roots of $F$ are distinct since $p>3$ and the sextic factor at $-2$ equals 2. In particular $U$ and $B$ are coprime. The degree over $w$ of the function field of $\cc$ is six, twice the degree over $w$ of the rational function field in $z$. Dividing by two for $E$ gives three. Since $p>3$ the extension is separable. The rational map extends over the smooth complete curve.
\end{proof}
Write $\pi:\dd\to E$ for the composite and $\omega_j=x^{j-1}dx/y$. The first six are a basis of regular differentials, by the orders at infinity and genus six. Let $\pi_*\omega_i=\lambda_i\eta$ denote their traces.
\begin{lemma}\label{tr}
We have
\[
 \pi^*\eta=\kappa(\omega_6-\omega_1+u(\omega_4-\omega_3)),\qquad
 (\lambda_1,\lambda_3,\lambda_6,\lambda_4)=\kappa^{-1}(-l_1,-l_3,l_1,l_3),
\]
where $l_1=(3+\sigma_0)/2$, $l_3=-\rho/2$. In particular
\[
 \kappa^2u=-36\sigma_0,\qquad l_1l_3/(\kappa^4u)=1/2592 .
\]
\end{lemma}
\begin{proof}
The pullback is $\kappa L\,dz/Y$. Substitute $dz/Y=(x^3-x^2)dx/y$ and expand.
The involution sends $\omega_j$ to $-\omega_{7-j}$. Adding its pullback gives $-(z^2+z-1)dz/Y$ and $-dz/Y$ for $j=1,3$, respectively. Trace preserves regularity by residue duality \cite[Ch.~III]{St}, so the last trace is a scalar times $\eta$ and may be computed at the fibre above infinity. The three simple poles of $w$ are $b,-b,\rho$ on the line, all branch values for $\cc$. At each, $L$ is a unit since the three norms are $-8,-8,-2$. Hence the pullback of $\eta$ does not vanish there and the three points over infinity are unramified. The sum of the three values of $1/L$ is
\[
 \frac{2(b^2-1+u)}{(b^2-1+u)^2-b^2}+\frac1{1+\rho+u}
 =-\rho/2 .
\]
For $(z^2+z-1)/L$ the sum is $3-ul_3=l_1$. The identities follow on multiplying the radicals.
\end{proof}

\section{Two positions in the Cartier matrix}\label{cartier}
Let $\mathcal V$ denote the Cartier operator, which in a separating coordinate keeps only monomials of exponent $pi-1$, takes $p$th roots of the coefficients and replaces the exponent by $i-1$. Equivalently, on $\sum_{j=0}^{p-1}f_j^p x^j dx$ it returns $f_{p-1}dx$. This description kills exact differentials and commutes with separable pullback, since a separating coordinate remains separating. Write $f=\xi^3+P\xi+Q$ and
\[
 A(t)=[\xi^{p-1}]f^h,\qquad J=[\xi^{p-1}]\xi f^h.
\]
The two degrees are below $2p-1$. Writing $1/v=f^h/v^p$ gives
$\mathcal V\eta=A^{1/p}\eta$, $\mathcal V(\xi\eta)=J^{1/p}\eta$. Similarly the $p$th power of the coefficient of $\omega_i$ in $\mathcal V\omega_j$ is
\begin{equation}\label{car}
 [x^{pi-j}](x^{13}+x)^h
 =\binom h{(p(2i-1)-(2j-1))/24}.
\end{equation}
A nonintegral or out-of-range lower argument has value zero. We use only positions $i=1,3$.
At split primes the pairs $j$ contributing in Lemma~\ref{tr} are $(1,3),(3,1),(4,6),(6,4)$ in increasing order of the four split classes. Indeed $2j-1$ is the least positive residue of $p(2i-1)$ modulo 24. The product of the coefficients after removing $\kappa$ is $u$ in each case. Comparing $\mathcal V\pi^*\eta=\pi^*\mathcal V\eta$ at the two positions and multiplying the equations after raising to $p$ gives
\begin{equation}\label{splitA}
 A^2=\frac{\kappa^2u}{(\kappa^2u)^p}R=\leg3p R .
\end{equation}
At an inert prime no regular differential contributes to either position by \eqref{car}. Thus $A=0$ by the same comparison.
\begin{lemma}\label{poles}
At inert primes, modulo regular and exact differentials on $\dd$,
\[
 \pi^*(\xi\eta)\equiv\sum_{j=1}^{6}(13-2j)\lambda_j\omega_{13-j}.
\]
\end{lemma}
\begin{proof}
The poles of the left side are double. Indeed, over infinity on $E$ the degree-three map is unramified by Lemma~\ref{tr}. Any fixed point of the first involution over this fibre would have $x=\pm1$ and hence $z=\pm2$, whereas $b,-b,\rho$ are roots of the sextic factor and the value of that factor at $\pm2$ is $2$. On $E$ the Laurent series in $\xi^{-1/2}$ has zero residue. Each $\omega_{13-j}$ has its only pole at infinity of order $14-2j\le12$ and zero residue. The leading pole at infinity is of order at most $12$, with no other negative terms by the expansion below. The double poles have zero residue by pullback. Since $p\ge13$, all required denominators $1,3,\dots,11$ are units, including at $p=13$. Local primitives of these polar parts therefore exist. Pair each such differential with a regular form by taking the negative sum of residues of its primitive parts times that form. At infinity of $\dd$, in parameter $v_0=x^{-1/2}$, one has
$\omega_i=-2v_0^{12-2i}(1+O(v_0^{24}))\,dv_0$.
Hence the pairing of $\omega_{13-j}$ against $\omega_i$ is
$4\delta_{ij}/(13-2j)$, with $\delta_{ij}$ the Kronecker symbol. The same expansion on $E$ starts with $-2\,d(\xi^{-1/2})$ for $\eta$, giving 4 for the pairing of $\xi\eta$ with $\eta$. Summing over fibres, or taking trace of residues, the left side pairs with $\omega_i$ to $4\lambda_i$. The difference therefore has primitive parts pairing to zero with every regular differential. To see sufficiency, bound these principal parts by an effective divisor $D_0$ and let $\ell$ denote the dimension of a Riemann--Roch space. The image of global functions has dimension $\ell(D_0)-1$. The annihilator of all regular differentials has dimension
$\deg D_0-g+\ell(K_{\dd}-D_0)$, since a differential annihilates all allowed principal parts precisely when it vanishes along $D_0$. These dimensions are equal by Riemann--Roch, and the first space is contained in the second by the residue theorem \cite[Ch.~I]{St}. A global function realizing the primitives therefore exists. Subtracting its differential leaves a regular form.
\end{proof}
For $\omega_{13-j}$ the required congruence becomes $2j-1\equiv-p(2i-1)\pmod{24}$. In the four inert classes the two $j$ are $(6,4),(4,6),(3,1),(1,3)$, respectively. The two lower arguments are the floors in $R$. For example the exponent subtracted in \eqref{car} is now $2(13-j)-1=24-(2j-1)$, the positive remainder of $p(2i-1)$ modulo $24$. The exact form in Lemma~\ref{poles} is killed by Cartier, and the regular remainder contributes to neither selected position at an inert prime. The products $\lambda_j\lambda_{j'}$ are all $l_1l_3/\kappa^2$ since the two signs agree in each pair. On the left we compare with $J^{1/p}\pi^*\eta$. This gives
\begin{equation}\label{js}
 J^2=\frac{(13-2j)(13-2j')l_1l_3}{\kappa^2(\kappa^2u)^p}R
 =\frac{(13-2j)(13-2j')}{2592}\leg3p R .
\end{equation}

\subsection{Returning to the cubic sum}
Momentarily vary $t$. Translation $\xi=X+1/12$ turns $f$ into $X^3+(X+t/27)^2/4$. The coefficient of degree $p-1$ of $f^h$ is unchanged since $\binom{j}{p-1}\equiv0\bmod p$ for $p\le j<2p-1$. Expanding the translated polynomial and using $h\equiv-1/2\bmod p$ gives
\[
 A(t)=\sum_{j=0}^{\lfloor p/3\rfloor}4^{j-h}\binom hj\binom{2h-2j}j(t/27)^j
 =\sum_{j=0}^{\lfloor p/3\rfloor}\binom{2j}j\binom{3j}j(t/27)^j .
\]
If $H_3(z)=\sum_{k<p}s_{3,k}(2z)^k$, then $H_3(4t(1-t))=A(t)^2$ in $\Fp[t]$. For completeness the formal series before truncation satisfy this identity by the quadratic transformation and Clausen square \cite[(N6.2), (N6.8)]{MS}. Alternatively substitute $z=4t(1-t)$ in the order-three equation of \S\ref{rec}. With $c=2/9$ its pullback is the symmetric square of $t(1-t)y''+(1-2t)y'-cy=0$. Indeed for $y''+ay'+by=0$ the operator on $y^2$ has coefficients $1,3a,a'+4b+2a^2,2b'+4ab$ in descending order. Both formal series have constant one and their successive coefficients are uniquely determined by the equation before reduction. Through degree $p-1$ all denominators are units. The cubic coefficients vanish modulo $p$ for $j> \lfloor p/3\rfloor$ up to $p-1$, so both reduced polynomials have degree less than $p$.

Write $\theta=t(1-t)(1-2t)^{-1}d/dt$. With
\[
 u_0=\frac{3-4t}{12(2t-1)},\quad v_0=\frac{-3}{2t-1},\quad
 M=-2v_0\xi^2+2u_0\xi-4v_0P/3
\]
substitution gives $-\theta f/2=(u_0+v_0\xi)f+M_\xi f-M f_\xi/2$.
Multiplying by $f^{h-1}$ turns the last two terms into $(Mf^h)_\xi$, whose coefficient at degree $p-1$ vanishes. Thus $\theta A=u_0A+v_0J$. At the original $t$ we have $4t(1-t)=1/2$ and $v_0^2=18$. Equation \eqref{splitA} gives the split claim. At inert primes the first derivative of the square vanishes and $T_3=\theta^2(A^2)=36J^2$. In \eqref{js} the integer factor is 5 or 77 and $(3/p)$ has signs $+,-,-,+$. Finally \cite[Theorem 14.6]{MS} gives
\[
 (S_3,S_4)\equiv\frac{p^2}{72T_3}(-7,-r)\pmod{p^3}.
\]
This proves Theorem~\ref{A}, since none of the four denominators vanishes in its residue class.

\section{Polynomial identities and endpoints}\label{rec}
We have $N=108,256$ and $b=216,2304$ in signatures three and four, respectively. Thus $z=1/2,1/9$, and $p>3$ in both cases.

For one signature suppress subscripts. Put $a_k=g_k/N^k$ for the factorial numerator $g_k$ and $z=N/b$ for base $b$. Thus the summand before any character twist is $a_k z^k$. Write $c=(d-1)/d^2$. The factorial ratios give
\begin{equation}\label{rat}
 (k+1)^3a_{k+1}=(k+1/2)(k^2+k+c)a_k .
\end{equation}
\begin{lemma}[Boundary and reciprocal weights]\label{weights}
Take a unit $z$ rational over $\Zp$ and an admissible prime for the signature. Use the untwisted sums. Then
\begin{align}
 2(1-z)ST&\equiv(1-z)K^2+zSK+cz(S^2-p^2),\label{product}\\
 (1-z)U&\equiv z(3T/2+(c+1/2)K+cS/2),\label{uc}\\
 C&\equiv2S+K/c-2(1-z)T/(cz)-p^2,\label{cc}\\
 D&\equiv2(1-1/z)K/c-S/c+(2+1/c)C-p,\label{dc}\\
 V&\equiv-4(1-z)T+(4z-2)K+(4zc-1)S .\label{vc}
\end{align}
All congruences use $p^3$ except \eqref{dc}, which uses $p^2$.
\end{lemma}
\begin{proof}
For \eqref{product} we give the polynomial calculation of \cite[(14.1)]{MS}. Put $F=\sum_{k<p}a_k v^k$, $\theta=v\,d/dv$, $G=\theta F$, $J=\theta G$. Differentiation gives
\begin{align*}
 \theta\{(1-v)(2FJ-G^2)-vFG-cvF^2\}
 &=2F\{\theta^3-v(\theta+1/2)(\theta^2+\theta+c)\}F\\
 &=-2p^3a_p v^p F .
\end{align*}
The last equality follows from \eqref{rat} including its first omitted term. The expression being differentiated has zero constant term. Its coefficient at $p+k$ is $-2p^3a_pa_k/(p+k)$, so only $k=0$ remains modulo $p^3$. By Lucas' theorem on the binomial factors, $a_p\equiv a_1=c/2\bmod p$. Set $v=z$ and use $z^p\equiv z\bmod p$.

The recurrence at $k=p-1$ gives $a_{p-1}\equiv-p^3\bmod p^4$ since the right factor is $-c/2\bmod p$. Denote deletion of the last summand by a prime. Summing the recurrence after multiplication by $z^{k+1}$ up to $p-2$ first directly and then after division by $k+1,(k+1)^2,2k+1$ gives \eqref{uc} and the exact identities
\begin{align*}
 T&=z(T'+K'/2+cS'-cC'/2),\\
 K&=z(K'-S'/2+(c+1/2)C'-cD'/2),\\
 (4T+2K+S+V)/8&=z(T'+K'+cS')/2.
\end{align*}
For the last one cancel $2k+1$ before reduction and use
$8j^3/(2j-1)=4j^2+2j+1+1/(2j-1)$. The combination vanishes at zero. The polynomial moments lose multiples of $p^3$ on deletion. In contrast $C-C'\equiv-p^2\bmod p^3$ and $D-D'\equiv-p\bmod p^2$, giving the stated corrections.
\end{proof}

\section{The second derivative at the Fricke point}\label{inert}
The following argument also supplies the split slopes at lower precision. For now $p>23$. We use the local formulas of \cite[(N6.2)--(N6.7), \S14.3]{MS}. Here are all functions needed to apply them. Define
\begin{align*}
 X&=1-2\rho/3,\quad Y=2-X,\quad u=(X-Y)(x-X)/(x-Y),\\
 P&=x(1-x)(1-9x),\quad M_3=(1+3x)^2,\quad M_4=1+18x-27x^2,\\
 t_3&=27x(1-x)^2/(1+3x)^3,\qquad t_4=64x/M_4^2,\\
 z&=4t_3(1-t_3),\quad w=4t_4(1-t_4),\quad B=M_4/M_3,\quad J=u_xP/M_3 .
\end{align*}
Choose an unramified coefficient ring containing $\rho$ and let $\sigma$ act by arithmetic Frobenius. The Fricke involution $x\mapsto(1/9-x)/(1-x)$ fixes $X,Y$ and sends $u$ to $-u$. All denominators and $J$ are units at $X$ by substitution, and $u_x(X)=1$. Write $F=H_3(z)$ and $G=\sum_{k<p}s_{4,k}(9w)^k$. The arguments at $X$ are $1/2,1/9$. Put $\delta=er$. If $W$ is the image coordinate under the canonical quotient, the cited identities read
\begin{equation}\label{local}
 G\equiv\frac{BF}{B^\sigma(W)},\qquad
 E=\frac{JF}{J^\sigma(W)},\qquad WE\equiv\delta p u
\end{equation}
modulo $p^2$ through degree two. Superscript $\sigma$ acts on coefficients. The ordinary quotient is used in the ring of Laurent series, with $W\equiv u^p\bmod p$ and at most a simple pole modulo $p^2$. The odd coordinate makes $W$ odd and $E$ even by the Fricke action and the identity $W'/p=1/E$ at this precision. In the inert case the double zero of $\bar F$ follows from Theorem~\ref{A} and the square identity. In the split case $F(0)$ is a unit. For clarity, we check the order and sign assertions in \eqref{local}. Work in the Laurent series ring over the unramified coefficient ring modulo $p^2$. A statement through degree two includes every negative power. The quotient on the ordinary locus commutes with the Fricke involution, because a prime-to-$p$ isogeny transports the canonical subgroup. Consequently $W$ is odd and $W'/p$ is even, where differentiation and division precede reduction. The relation with $E$ follows by differentiating in the Tate parameter, using $q\,du/dq=J\Theta_3$ and the truncated period quotient of \cite[(N6.3)]{MS}. For the first identity the same derivative calculation with $J/B$ gives the factor $B/B^\sigma(W)$. The identities hold at the generic point of the reduction by expansion at the cusp. No canonical subgroup at the supersingular point is required.

To make the pole estimate explicit let $A_p^*$ be the truncated Zagier C period and $G_p^*$ the signature-three Gauss truncation of \cite[(N6.3)]{MS}. The identity relating the corresponding full periods gives
\[
 1+3x^\phi\equiv (1+3x) A_p^*(x)/G_p^*(t_3)\pmod{p^2}.
\]
Subtract $1+3x^p$ before reducing. After division of the numerator by $p$, the denominator modulo $p$ is a unit or has a simple zero: the Gauss equation has ordinary point $t_3(X)$, the Legendre polynomial solution has degree less than $p$, and $t_3'(X)$ is a unit. Taylor expansion of the change of parameter preserves the pole bound. Hence $W\equiv u^p+pL\bmod p^2$ with $L$ of pole order at most one. The reduction of $F$ is a unit in the split case and has order two in the inert case by the Cartier computation and the square identity. In the latter case its constant term vanishes even modulo $p^2$ by \cite[(N6.8)]{MS}: interpolate the Clausen square in the parameter $b$ of $\binom bk\binom{-1-b}k$ at $n$ and $n-p$, $n=\lfloor p/3\rfloor$. At both integers the two series terminate before $p$. The evaluation at $b=n-p/3$ has error divisible by $(b-n)(b-n+p)$, and modulo $p$ the Gauss value is zero.

At a split point, $W'=p/E$ excludes a pole, and $[u]W=p/\bar E(0)$ modulo $p^2$. At an inert point $E$ is regular because $\bar F$ absorbs the pole in the correction to $1/J^\sigma(W)$. If $\bar E=e_2u^2+\cdots$, then $[u^{-1}]W=-p/e_2\bmod p^2$. Terms of $W$ below degree $p$ are multiples of $p$, and parity removes even terms of $WE$. This proves its two possible leading signs and excludes negative terms in $WE$ at this precision. Also $W^n$ for $n\ge2$ starts in degree at least $p-1$ modulo $p^2$.

Write $a,b,q,l$ for the logarithmic derivatives of $z,w,J,B$ in $u$ at zero, and $a_2,b_2$ for the second logarithmic derivatives of $z,w$. We use rational derivatives, without choosing a logarithm. Expanding $B^\sigma(W)^{-1}$ gives
\begin{equation}\label{exp}
 G\equiv rB/B(0)\left(F-\delta p u\frac{\sigma(J(0)l)}{J}\right),
\end{equation}
since $B(0)=\rho$. The coefficient of $u$ in $JF=EJ^\sigma(W)$ is $\delta p\sigma(J(0)q)$. The identities
\[
 a=-18-27\rho/2,\qquad b=-36-24\rho,\qquad q=a/6,\qquad l=q-b/8
\]
follow from $u_{xx}(X)=-2/(X-Y)$. As $J(0)a=-\rho/2$ and $a/b=3\rho/8$, the first derivatives give
\[
 aK_3+qS_3=\delta p\sigma(J(0)q)/J(0),\qquad
 bK_4=r(aK_3+lS_3-\delta p\sigma(J(0)l)/J(0))
\]
modulo $p^2$. Thus $6K_3+S_3\equiv8K_4+S_4\equiv ep\bmod p^2$, using $S_4\equiv rS_3$.

At an inert prime $S_3\equiv0\bmod p^2$, so \eqref{exp} eliminates the unknown first-order correction in its own quadratic coefficient. Explicitly, with $A=p\sigma(J(0)l)/J(0)$ we have $bK_4=r(aK_3+A)$ and
\begin{align*}
 b^2T_4+b_2K_4
 &\equiv r(a^2T_3+a_2K_3+2laK_3+2(l-q)A)\\
 &\equiv r(a^2T_3+(a_2+2qa)K_3)+2(l-q)bK_4\pmod{p^2}.
\end{align*}
For $f=z,w$ the second logarithmic derivative is
$(f_x/f)_x-u_{xx} f_x/f$ at $X$. This gives
\[
 (a_2+2qa)/b^2=-3/32,\quad -1/4-b_2/b^2=-1/16 .
\]
The norm of $b$ is 144. We obtain $T_4\equiv9rT_3/32-3rK_3/32-K_4/16$ and the first formula in Theorem~\ref{B}. Equation \eqref{cc} gives $C_3\equiv3ep/4-9T_3$. Hence $128eT_4\equiv4C_3-(1+e)p$. For signature four the remaining substitutions modulo $p^2$ are
\[
 8U_4=3T_4/2+11K_4/16,\quad C_4=16K_4/3-256T_4/3,
\]
\[
 D_4=-256K_4/3+22C_4/3-p,\qquad V_4=-32T_4/9-14K_4/9.
\]
For signature three, $U_3=3T_3/2+13K_3/18$, $D_3=-9K_3+13C_3/2-p$, $V_3=-2T_3$. Inserting the slopes yields all remaining entries of Theorem~\ref{B}. The finite evaluations below cover the four small inert primes.

We may now recover the inert unweighted formulas of \cite[Theorem 14.6]{MS} directly. The two $S_d$ vanish modulo $p^2$, using the square identity above and \eqref{exp}. The second moments are units by the first line of Theorem~\ref{A} and $T_4\equiv9rT_3/32\bmod p$. With $j=6,8$, respectively, \eqref{product} and $K_d\equiv ep/j\bmod p^2$ give
\[
 \frac{S_d}{p^2}\equiv
 \frac{j^{-2}-cz/(1-z)}{2T_d}\pmod p.
\]
The two numerators are $-7/36,-1/128$, respectively. This yields $-7/(72T_3)$ and $-r/(72T_3)$, giving the last two rows of Theorem~\ref{A} without a separate unweighted comparison. For the small inert primes the same algebra follows by evaluating $S_d,K_d,T_d$ with the recurrence below.

\section{Split first moments and the two residue tables}\label{split}
The quartic equality in Lemma~\ref{mixed} follows also from \cite[(4.3)--(4.4)]{S26}. We derive both equalities together by a modular argument. We specialize the differentiation in \cite[proof of Theorem 1.22]{Be}, using the choice of matrices in \cite[\S14.3.2 and proof of Theorem 14.7]{MS}. The values of the logarithmic derivatives here follow directly from the rational Fricke coordinate of \S\ref{inert}.
\begin{lemma}\label{mixed}
At split primes $p>23$ one has
\[
 6K_3+S_3\equiv8K_4+S_4\equiv ep\pmod{p^3}.
\]
\end{lemma}
\begin{proof}
Set $\Delta=\sqrt{-6}$ and $\beta=\Delta/6$. This is the level-six point with $x(\beta)=X$ in \cite[\S14.3.1, row 24]{MS}. Write $v=z,w$ for the two arguments and $j=6,8$, respectively. The modular period $\Theta$ of weight two is the full hypergeometric series in $v$, of level $N_0=3,2$ respectively. The normalized parameter for its integral series is $v/N$, which does not change Euler derivatives. These periods satisfy Assumption II of \cite[Remark 1.14]{Be}, as verified in \cite[\S14.3.2]{MS}. The character at the Fricke element of the respective level is $-1$, because $t_d$ goes to $1-t_d$ in the logarithmic derivative of $t_d/(1-t_d)$.

Let dots denote differentiation in the period ratio. For $v=z,w$, put $J_v=J,J/B$, respectively, so $J_v=\dot u/(2\pi i\Theta)$ by \cite[(N6.2)]{MS}. At the centre one has
\[
 \frac{(d/du)\log J_v}{(d/du)\log v}=\frac1j
\]
by the values $q=a/6$, $q-l=b/8$ above. Differentiating $u(-1/(6\tau))=-u(\tau)$ twice at $\beta$ gives $\ddot u/\dot u=-2/(\beta-\bar\beta)$. Hence
\[
 \delta=\frac{v}{\dot v}\left(\frac{2}{\beta-\bar\beta}
                   +\frac{\dot\Theta}{\Theta}\right)=-1/j .
\]
In particular the derivative of the argument is nonzero and $\delta$ is a unit.

Choose $\lambda=g+h\Delta$ of norm $Ep$, with signs or the embedding chosen so that $\lambda$ is a $p$-adic unit. Here are the data, with $\chi$ the character at the indicated divisor $E$.
\[
\begin{array}{c|rrrr}
 p&d&E&\lambda&\chi\\\hline
 x^2+6y^2&3,4&1&x+y\Delta&1\\
 2x^2+3y^2&3&3&3y+x\Delta&-1\\
 2x^2+3y^2&4&2&2x+y\Delta&-1
\end{array}
\]
Thus $\chi=e$. The matrix condition uses $c_0=6h$, $d_0=g$, so $N_0\mid c_0$, $E\mid d_0$, $c_0|\beta|^2=h$ and $\operatorname{Tr}\beta=0$. To avoid a stronger denominator assumption on $\beta$, take $c'=-c_0$, $d'=d_0$ and solve $a'd'-b'c'/E=1$. A common divisor would divide $p$ by $p=d_0^2/E+(6/E)h^2$, whereas $p\nmid c_0$. The matrix with rows $(Ea',b')$, $(c',d')$ sends $\beta$ to $(\beta+k)/p$ with $k=a'c'|\beta|^2+b'd'/E$ integral.

The corresponding branch of the Hecke polynomial is $p^2\Theta(\tau)/\Theta((\tau+k)/p)$. The weight-two transformation gives value $\vartheta=\chi\lambda^2/E$ at $\beta$ and logarithmic derivative $(1-\bar\lambda/\lambda)\delta$ with respect to $\log v$. More explicitly the automorphy factor has denominator $c'\beta+d'=\bar\lambda$. On logarithmic differentiation the term $2c'\bar\lambda/(Ep)$ occurs with a minus sign, giving $(1-\bar\lambda/\lambda)2/(\beta-\bar\beta)$ in addition to the period derivative term.

By \cite[Proposition 5.1 and proof of Theorem 1.22]{Be}, on this unit branch the truncation and its Euler derivative agree with those of the root modulo $p^3$. More precisely with $t=v/N$ and root variable $Y_0$ write the polynomial after division by $Y_0^p$ as
\[
 A_p(t)Y_0+B_p(t)+p^3L_p(Y_0,t),\qquad
 A_p\equiv1\bmod p,\quad A_p(t)H_{d,p}(Nt)+B_p(t)\equiv0\bmod p^3 .
\]
Here $H_{d,p}(v)=\sum_{k<p}a_kv^k$. The latter relation holds coefficientwise, and $L_p$ is integral, polynomial in $t$ and Laurent in $Y_0$. At a unit root both partial derivatives of $L_p$ are integral. Thus the Implicit Function Theorem applies since $A_p+p^3\partial_{Y_0}L_p$ is a unit. The derivative of the root equals that of $-B_p/A_p$ modulo $p^3$ by the differentiated equation. The second relation gives the same derivative for the truncation. The matrix check above is the only modification needed for this centre. It follows that
\[
 K_d\equiv\vartheta(1-\bar\lambda/\lambda)\delta
          \equiv(\chi p-S_d)/j\pmod{p^3}.
\]
\end{proof}
This calculation also gives $S_3\equiv eS_4\equiv L-2p-p^2/L\bmod p^3$ as in \cite[Theorem 14.6]{MS}. Indeed the norm of $\lambda^2/E$ is $p^2$ and its trace is $4g^2/E-2p$. For $C_*(t)=t-2p-p^2/t$ the unit root is therefore $C_*(4g^2/E)$ modulo $p^3$. In the second row $4g^2/E=12y^2=4p-L$, so $-C_*(4p-L)\equiv C_*(L)$, while in the other rows $4g^2/E=L$. Multiplication by the listed character gives the assertion. Equation \eqref{product} yields
\[
 T=\frac{K^2}{2S}+\frac{zK}{2(1-z)}+
 \frac{cz}{2(1-z)}(S-p^2/S)\pmod{p^3}.
\]
Insert $K=(ep-S)/j$ with $j=6,8$. In $K^2/S=(S-2ep+p^2/S)/j^2$ the denominator only requires the first digit. This gives
$T_3=S_3/24+ep/18-7p^2/(72S_3)$ and
$256T_4=3S_4-2ep-p^2/S_4$.
Substitution in \eqref{uc}--\eqref{vc} gives Theorem~\ref{C}. For example $C_3=7S_3/8+ep/4+7p^2/(8S_3)-p^2$.
For the first digit the slopes in \S\ref{inert} suffice. The split congruences $8C_3\equiv7S_3$ and $3C_4\equiv eS_3$ and the inert ones $C_3\equiv-9T_3$, $3C_4\equiv-8eC_3$ now give Corollary~\ref{D} by Theorem~\ref{A}.

\section{Small primes, scope and examples}
For $p\le23$ the following finite calculation completes the proofs. In each column take the least residue modulo $p^3$ for split primes, $p^2$ otherwise.
\[
\begin{array}{r|rrr|rrr}
 p&T_3&U_3&C_3&T_4&U_4&C_4\\\hline
5&17&52&97&36&116&94\\
7&34&164&287&143&3&300\\
11&830&84&1216&518&622&1192\\
13&72&108&80&100&126&38\\
17&202&218&120&213&228&116\\
19&116&193&324&117&301&257\\
23&167&331&199&374&27&339
\end{array}
\]
For each row initialize $s=1$, accumulate $1,k,k^2,k^3$ times $s$ for $k=0,\ldots,p-1$ and update $s$ by \eqref{rat} times $z$ up to $k=p-2$. The resulting slopes $6K_3+S_3,8K_4+S_4$ both reduce to $ep$ at the indicated precision. The values of $L$ in the first three rows are $8,4,32$, respectively. Equations \eqref{cc}--\eqref{vc} give the reciprocal values, so the table and the slopes suffice. For example at $p=13$ we get $R=2$ modulo 13 and $T_3=7$ modulo 13. Thus $72T_3/R=5$ in $\mathbb F_{13}$.

Theorem~\ref{A} handles \cite[5.28]{SA}. Theorems~\ref{B}--\ref{C} and Corollary~\ref{D} address \cite[5.29--5.30]{SA} and \cite[2.30--2.31]{SP}. The inert relation $V_3\equiv2C_3/9-ep/6$ for $p>23$ already follows from \cite[(N6.12), (N6.15)]{MS}. The older reciprocal statements \cite[2.28--2.30]{SC} follow by reducing precision. The separate Cartier calculation up to $72T_3/R$ needs neither transfer nor a choice of crystalline sign. Extending the calculation to a different discriminant requires an elliptic projection and a new determination of its two trace factors.

\section{Code and reproducibility}

The code, exact-arithmetic output records and computational certificates
for this manuscript are deposited in the common reproducibility archive
\cite{zenodoR5}, DOI
\href{https://doi.org/10.5281/zenodo.25674100}{10.5281/zenodo.25674100}.
The archive's \path{PAPER_INDEX.csv} identifies the scripts and their
matching recorded outputs for this paper. The files are located in \path{Reproducibility/R2/code}.
The root \path{README.md} and the README in each calculation directory
give replay instructions, required software, the role of the finite
checks and the optional CUDA configuration. The archive distinguishes
calculations used in proofs from numerical diagnostics and retained
historical tests. The SHA-256 manifest identifies the exact deposited
files. Finite prime sweeps are not substitutes for arguments valid at
all primes.

Use Python 3.12 and SymPy 1.14. Run \path{verify_r24_81.py} for the map and traces and \path{check_quartic82.py} for the derivative coefficients with assertions enabled. The rational calculation in \path{periods82.py} includes the primes from 5 through 251. The accompanying CUDA verification of the two slopes and quartic tables through 50000 is a finite test. The formulas for arbitrary primes use the proofs above.

\paragraph{Independent finite check.}
The accompanying \href{https://github.com/sapinedamo/supercongruences-atlas/tree/main/tools/period_jets}{CUDA and Python programs} check the first three moments at $216$ and $2304$ and their quadratic identities.
Compile \path{jets84.cu} with NVCC and run
\path{python jets84.py --portable ./jets84} with assertions enabled.
The recorded run used an RTX 3050 Laptop GPU, with the PrimeLabCUDA
2.0.0 sieve checked by trial division. It covered the $5{,}131$
primes from 5 through $49{,}999$. Direct integer binomial sums
independently checked the output through 251. The common receipt
\path{jets84.json} records the ranges, counts and SHA-256 checksum.
These finite tests do not prove the comparison or any uniform claim.

\section*{Provenance}
OpenAI ChatGPT and Codex assisted in the derivations, computation, drafting and checking of this manuscript. The stated finite checks are distinct from formal verification. Independent human review of this draft and of its comparison inputs is pending.

\end{document}